\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Annular modulus characterizations of reciprocity},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Metric surfaces, reciprocal surfaces, annular modulus, weak quasiconformality}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Annular modulus characterizations of reciprocity]{Annular modulus characterizations of reciprocity}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\HH}{\mathcal H}
\newcommand{\Lip}{\operatorname{Lip}}
\begin{document}
\begin{abstract}
For metric surfaces of locally finite Hausdorff area, a uniform upper bound on the product of connecting and strictly separating annular moduli is equivalent to reciprocity of the interior. If the second family instead consists of all nonzero-winding loops, including those touching the boundary, the same test characterizes reciprocity of the entire surface. In both formulations the optimal universal upper bound is $\pi^2/4$.
\end{abstract}
\maketitle

\section{Introduction}
For a round Euclidean annulus of radii $r<R$, the $2$-moduli of radial connections and winding separators are $2\pi/\log(R/r)$ and $\log(R/r)/(2\pi)$, respectively; their product is one. In a general metric surface, it is not possible to derive this duality from conformal coordinates before establishing that such coordinates exist. Rajala \cite{Raj} used quadrilateral reciprocity to characterize quasiconformal parametrizability in the plane and sphere setting. The weak parametrizations developed for general metric surfaces by Ntalampekos and Romney \cite{NR} permit one to ask conversely which geometric tests force the parametrization to be a homeomorphism.

The annular formulation is tempting because annuli probe the geometry surrounding a possible collapsed fiber, rather than merely crossing a prescribed quadrilateral. For surfaces with boundary, however, the distinction between loops in the interior and loops allowed to meet a boundary arc is essential. In particular, an annular test intended to recognize uniformization across the boundary must detect degeneration there. We examine all three separator conventions below and determine which part of the surface each test controls. This gives an intrinsic characterization of the interior and, with the appropriate family, of the surface including its boundary; the sharp numerical threshold is retained in either case.

Let $X$ be a metric surface, namely a metric space homeomorphic to a two-manifold possibly with boundary, and assume its Hausdorff area $m=\HH_X^2$ is locally finite, normalized as Euclidean area. Write $\Mod$ for the $2$-modulus of curve families; admissibility requires a nonnegative Borel density to have line integral at least one along every rectifiable curve of the family. Only rectifiable curves impose constraints; on compact sets of finite area, locally rectifiable curves of infinite length are automatically admissible for $\rho+\varepsilon$ for every $\varepsilon>0$.

Let $A\subset X$ be an embedded closed topological annulus, with its two boundary components being Jordan curves. Write $M(A)$ for the modulus of the family of paths in $A$ joining those two components. We distinguish three definitions of a second family:
\begin{itemize}
\item $S(A)$ is the modulus of the \emph{strictly separating} paths, whose compact image has the two boundary components in distinct connected components of its complement in $A$. In particular a strictly separating path is disjoint from both boundary components.
\item $L(A)$ is the modulus of all closed paths in $A$ of nonzero winding number in an annular coordinate, including loops meeting either boundary component.
\item $I(A)$ is the modulus of all paths in $A$ whose image meets every topological path joining the two boundary components, regardless of the latter path's rectifiability.
\end{itemize}
Thus $S(A)\le I(A)$ and $L(A)\le I(A)$. The winding condition is independent of the choice of annular coordinate. Both strictly separating paths and nonzero-winding closed paths belong to the third family. For the latter assertion, embed the annular coordinates in a standard round annulus; a connecting path in the complement of a loop would transport the winding number from its nonzero inner value to its zero outer value, which is impossible. If the connecting path touches the loop at either endpoint, it already meets it.

Ntalampekos \cite[Problem 5.11]{Nta} asks whether reciprocal metric surfaces are characterized by a uniform upper bound on the product of the moduli of connecting and separating curve families in closed annuli. The survey's definition of a metric surface permits boundary. The existing characterization by quadrilateral modulus products, with an extra point-capacity condition at boundary points, is stated in \cite[Theorem 5.10]{Nta}, following Ntalampekos--Romney \cite{NR}. Their paper uses weak parametrizations and regular level sets to exclude collapsed fibers under upper quadrilateral reciprocity; Ikonen \cite{Ikonen} studies boundary extensions and examples of noninjective extensions. We show that annular reciprocity distinguishes the interior and the boundary depending on the definition of separator. In the reverse direction we give an upper bound on the corresponding modulus products for reciprocal surfaces using an incidence argument on smooth Riemannian surfaces.

\begin{theorem}\label{main}
For any metric surface $X$ of locally finite Hausdorff area, taking the supremum over all embedded closed annuli, one has
\[
 \sup_A M(A)S(A)<\infty
 \quad\Longleftrightarrow\quad \operatorname{int}X\text{ is reciprocal}.
\]
When the supremum is finite, it is at most $\pi^2/4$, with an optimal universal constant. Thus for surfaces without boundary the strict-separation interpretation answers Problem 5.11 affirmatively. It fails to characterize reciprocity of the entire surface when boundary is allowed.
\end{theorem}

\begin{theorem}\label{loops}
If the tests run over all embedded closed annuli, including annuli whose outer boundary partially lies on the surface boundary, then
\[
 \sup_A M(A)L(A)<\infty
 \quad\Longleftrightarrow\quad X\text{ is reciprocal}.
\]
The same statement holds with $I(A)$ in place of $L(A)$. In either version the finite supremum is at most $\pi^2/4$, with an optimal universal constant.
\end{theorem}

Assuming only local finiteness of $\HH_X^2$, we first show that a uniform annular modulus bound prevents any interior fiber of a weak planar parametrization from being nondegenerate. The main step reduces an arbitrary collapsed continuum to a round disk, then uses two rays issued from diameter-realizing endpoints of the original fiber to produce the required separating arcs. Afterwards a ring-modulus criterion for the inverse of a homeomorphism gives interior quasiconformality. The distinction at the boundary is established by explicit thin annular regions: their modulus bounds exclude boundary collapse and control paths across narrow boundary strips. Section~2 proves the two-arc obstruction, Section~3 excludes nontrivial interior fibers, and Section~4 treats boundary fibers and upgrades the parametrization. Section~5 gives the upper intersection bound; Section~6 distinguishes the two boundary tests and attains the sharp constant.

\section{A two-arc obstruction to annular reciprocity}
The obstruction combines two small-scale arc families: one controls connection to a common point and the other forces separation. We use admissibility inequalities throughout, without assuming existence of minimizing densities. Let $U$ be a bounded planar Jordan domain and let $V$ be a metric closed topological disk. Suppose $f:\overline U\to V$ is continuous and onto, has connected fibers, maps boundary onto boundary with $f^{-1}(\partial V)=\partial U$, and satisfies
\begin{equation}\label{weak}
 \Mod(\Gamma)\le K\Mod(f\Gamma)
\end{equation}
for every curve family in $U$, with finite $K>0$. Here the source measure is Euclidean area. The preimage of every compact connected subset of $V$ is connected: if the compact preimage were separated into two nonempty disjoint compact sets, connected fibers would meet at most one of them, so their two compact images would partition the given connected target set. 

\begin{lemma}\label{twoarc}
Assume an interior point $p\in\operatorname{int}V$ has a nondegenerate fiber $E=f^{-1}(p)$. Suppose there are $\xi\in U$, $r>0$ with $\overline B(\xi,3r)\subset U$, and two families of simple compact arcs $H_j,P_j$ in $V$ avoiding $p$, with the following properties:
\begin{enumerate}
\item $H_j\subset\operatorname{int}V$; $P_j$ joins an interior point to $\partial V$ and meets that boundary only at its final endpoint.
\item Their complete preimages $D_j=f^{-1}(H_j)$ and $T_j=f^{-1}(P_j)$ satisfy $D_j\subset B(\xi,r)$ and $T_j\subset\overline U\setminus\overline B(\xi,3r)$.
\item Their diameters have a common positive lower bound, and
\[\eta_j=\max\{\dist(E,D_j),\dist(E,T_j)\}\to0.\]
\end{enumerate}
Then there exist closed annuli $A_j$ contained in $\operatorname{int}V$ with $M(A_j)\to\infty$, while each of $S(A_j)$ and $L(A_j)$ has a common positive lower bound.
\end{lemma}
\begin{proof}
Write $W=f(\{z:r\le|z-\xi|\le2r\})$. It is compact within the interior of $V$ and disjoint from both $H_j$ and $P_j$ by the assumptions on their complete preimages. Removing the arc $P_j$ from the interior disk of $V$ leaves a simply connected planar topological disk: an embedded arc attached to the boundary can be straightened topologically, or one can use that the complement in a planar spherical coordinate is connected and the remaining open domain is connected. Thus choose within this open domain a closed Jordan disk $B_j$ whose interior contains $W\cup H_j$; for instance use a disk exhaustion after parametrizing the simply connected domain. The compact arc $H_j$ has arbitrarily small topological closed disk neighborhoods. Since it is disjoint from the compact set $W$, choose such a closed disk $C_j$ inside $\operatorname{int}B_j$, with $H_j\subset\operatorname{int}C_j$ and $C_j\cap W=\varnothing$. Put $A_j=B_j\setminus\operatorname{int}C_j$. It is a closed annulus in $\operatorname{int}V$.

For $r<s<2r$ consider the image of the source circle $C_s=\partial B(\xi,s)$. It lies in the interior of $A_j$. Any path from $H_j$ to $P_j$ avoiding $f(C_s)$ would have compact connected preimage avoiding $C_s$ and meeting both $B(\xi,r)$ and its $3r$ exterior. A connected set with points on both sides of that source circle must meet it, a contradiction. In particular $f(C_s)$ strictly separates the two boundary curves of $A_j$: a path joining those boundaries in its complement could be extended to $H_j$ inside $C_j$ and to $P_j$ in the exterior of $\operatorname{int}B_j$ inside $V$, by path connectedness of these regions and their disjointness from $f(C_s)$. The complement of the compact image in the annulus is relatively open and locally path connected, so the path obstruction also gives separation in different connected components.

The closed path $f|_{C_s}$ also has winding number $\pm1$ in $A_j$. To see this, fix a point $q\in H_j$ and identify $V$ with a planar closed disk. Its full preimage lies strictly inside $C_s$. The source circle is homotopic to $\partial U$ in the closed disk minus that preimage, by the topology of the surrounding annulus. After composition with $f$ this homotopy avoids $q$. The map on $\partial U$ is a monotone surjection onto $\partial V$ (connected fibers); such a map of circles has degree $+1$ or $-1$, since it is obtained by collapsing connected closed arcs in their cyclic order, possibly reversing orientation. Its winding number about $q$ is therefore $\pm1$, as is that of $f|_{C_s}$. Since $q$ lies in the inner disk $C_j$, this is the same annular winding number.

The Euclidean source circle family for $r<s<2r$ has modulus at least $\log2/(2\pi)$: along each circle a density with integral at least one has squared integral at least $1/(2\pi s)$ by Cauchy--Schwarz, and integrating over $s$ gives the bound. The circles lie in $U$, and their images belong to both separating families. Hence both $S(A_j)$ and $L(A_j)$ are at least $\log2/(2\pi K)$ by \eqref{weak}.

It remains to estimate the connecting modulus. For $F_j=D_j$ or $T_j$ choose $x_j\in E$ minimizing the distance to $F_j$. Fix $s_0>0$ smaller than the distance of $E$ to $\partial U$ and smaller than one third of the common positive lower bound of the diameters of $E,D_j,T_j$ (decreasing it if necessary). Each circle $\partial B(x_j,s)$ for $\eta_j<s<s_0$ meets both $E$ and $F_j$: each connected set has a point at distance at most $\eta_j$ (or zero for $E$) from $x_j$ and a point at distance at least half its diameter, hence attains every intermediate distance. Select one connecting subarc on each such circle; these subarcs lie entirely in $U$. Every admissible density for this family has squared integral on that circle at least $1/(2\pi s)$, since the subarc length is at most the circumference. Thus the modulus of either source family is at least $(2\pi)^{-1}\log(s_0/\eta_j)$, for $j$ with $0<\eta_j<s_0$. Their image families consist of paths from $p$ to $H_j$ on one side and from $p$ to $P_j$ on the other. Each has modulus at least $(2\pi K)^{-1}\log(s_0/\eta_j)$ by \eqref{weak}.

Take a density admissible for connecting paths in $A_j$, extended by zero outside $A_j$. If there were a rectifiable image path on each side of line integral less than $1/2$, concatenating them at $p$ (reversing one) would yield a rectifiable path from $H_j$ to $P_j$, hence with a connecting subpath of $A_j$, of total integral less than one. Thus $2\rho$ is admissible for at least one of the two image families, so $\int\rho^2\dd m$ is at least one fourth of the smaller of their moduli. Consequently
\[
 M(A_j)\ge\frac1{8\pi K}\log(s_0/\eta_j)\longrightarrow\infty .
\]
This completes the proof.
\end{proof}

\subsection{Excluding collapse along regular circles}
Call an interior Jordan curve $J\subset V$ regular for $f$ if its entire preimage $J'$ is a Jordan curve. On such a curve every fiber is a compact connected subset of $J'$. Suppose the strict annular product is uniformly bounded, or instead the nonzero-winding annular product is uniformly bounded. We claim $f|_{J'}$ is a homeomorphism.

If not, some fiber over $p\in J$ is a nondegenerate proper closed arc of $J'$, with distinct endpoints $a,b$. The restriction from its complementary open arc in $J'$ to $J\setminus\{p\}$ is an onto interval map with connected fibers, so it is monotone in one of the two directions. Choose the direction so approaching $p$ along one side of $J$ corresponds to approaching $a$ in the preimage arc, and the other side corresponds to $b$. Along the side approaching $a$ choose simple arcs $H_j$ ending at a fixed nearby image point on that side, with the other endpoint tending to $p$ but not equal to $p$. The full preimages lie in a fixed arbitrarily small neighborhood of $a$ if this fixed point was chosen sufficiently close: in interval coordinates the preimages of the shrinking one-sided intervals tend towards $a$, by monotonicity and continuity. Their distances to $E$ tend to zero, and all contain a fixed nondegenerate compact image subarc's preimage once $j$ is large, so their diameters have a uniform positive lower bound.

On the opposite side construct the arc from a point tending to $p$ to another fixed nearby point on $J$, then extend it to the target boundary by a fixed simple arc on the exterior side of $J$ (meeting $J$ only at the joining point and the target boundary only at its endpoint). The resulting $P_j$ are simple arcs avoiding $p$. Their preimages along the first portion approach $b$ from outside $E$ and their union closure meets $E$ only at $b$, by the interval monotonicity. The extension portion has compact preimage disjoint from $E$. Hence all their preimages, for $j$ large, stay a positive distance from $a$. Their distance to $E$ tends to zero and their diameters have a common positive lower bound from the fixed extension subarc. Choose $\xi=a$ and a small fixed $r$ satisfying the ball condition of Lemma~\ref{twoarc} and the exterior constraint for $P_j$, then choose the fixed initial-side arc for $H_j$ small enough for its entire preimage to lie in $B(a,r)$. The two-arc obstruction contradicts either uniform bound. Thus every regular curve has only single-point fibers.

\section{Excluding arbitrary compressed interior fibers}
We show that under either annular bound no interior fiber of a weak planar parametrization can be nondegenerate. The proof uses the availability of arbitrarily small regular Jordan circles and then a separation property specific to a diameter-maximal fiber.

\subsection{A basis of regular Jordan neighborhoods}
Let $O\subset\operatorname{int}X$ be an open topological disk. By the weak uniformization theorem of Ntalampekos--Romney \cite{NR}, also stated in \cite[Theorem 6.1]{Nta}, there is a planar weakly quasiconformal proper monotone surjection $h$ onto $O$, with a disk or plane as source and one-sided constant $K=4/\pi$. We use here the local level-set argument in the first part of the proof of \cite[Lemma 7.4 in the preprint numbering]{NR}. It gives a basis at each point of $O$ of closed Jordan disk neighborhoods whose boundary curves have complete preimages that are Jordan curves. For the reader's convenience, we briefly summarize this local level-set argument.

For a point $x_0\in O$, the distance function on $O$ is Lipschitz and its composition with $h$ is a continuous locally $W^{1,2}$ planar function, by the analytic definition of weak quasiconformality and the upper-gradient chain inequality. By the metric coarea and planar Sobolev level-set facts used in \cite[proof of Lemma 7.4 in the preprint numbering]{NR}, for almost every sufficiently small level $t>0$ both distance level sets in the target and corresponding composition level sets in the parameter domain have components homeomorphic to a point, interval, or circle. To apply these facts locally take compact interior neighborhoods containing the levels and use properness of the parametrization to remain on compact source neighborhoods. The target level set separates the center from the exterior, and there is a separating component; as in the cited argument, it must be a Jordan curve $J$. It bounds a small closed Jordan neighborhood of $x_0$; in a local topological disk coordinate one can make the entire bounded side arbitrarily small by choosing the levels near $x_0$. Properness and monotonicity give a compact connected set $h^{-1}(J)$, contained in one component of the source composition level set. It separates the center fiber from the exterior, by continuity and the separation by $J$. Thus the containing component must be a Jordan curve, and a proper connected subset of that circle cannot separate the plane. Hence the entire preimage equals the circle. The preimage of the disk bounded by $J$ is the corresponding closed Jordan disk in the source, since membership in either complementary side is preserved by continuity off the preimage circle, with the unbounded side determined by properness. This establishes the desired basis of regular Jordan neighborhoods in $O$.

Fix any point to be considered and choose such a closed target disk $V$ with that point in its interior. The restriction of $h$ to its closed source preimage satisfies the hypotheses on the proper monotone map in Section 2, including the boundary condition and weak constant in the interior. The regular-curve argument of that section now shows that all regular curves contained in $\operatorname{int}V$ have singleton fibers. Choose a smaller regular closed disk $W\subset\operatorname{int}V$ containing the point under consideration. Its boundary has singleton fibers. Uniformize its closed Jordan source preimage by the standard conformal map from the disk, extended homeomorphically to the boundary by the Carath\'eodory theorem for Jordan domains. Write the resulting map as $f:\overline{\mathbb D}\to W$. It is continuous, onto, monotone with the boundary mapping homeomorphically to the boundary of $W$, and it satisfies \eqref{weak} in the open disk by invariance of planar modulus under conformal coordinate changes. Every interior point of $W$ has arbitrarily small Jordan disk neighborhoods whose boundary consists entirely of singleton fiber values, because the original regular curve basis and the previously proved conclusion still apply.

\subsection{Choose a diameter-maximal fiber}
If $f$ is not injective, choose a fiber $E=f^{-1}(p)$ of maximal Euclidean diameter $d>0$. The maximum exists by compactness of the set
$\{(z,z')\in\overline{\mathbb D}^2:f(z)=f(z')\}$ and continuity of distance. Boundary fibers are singletons, so $E$ is compact in the interior. The continuum $E$ does not separate the sphere: the target disk minus $p$ is path connected; any two source points of the closed disk outside $E$ have image points joined by a compact path avoiding $p$ and hence belong to the connected full preimage of that path avoiding $E$. The exterior of the source disk attaches along its boundary, all disjoint from $E$. Thus the complement of $E$ in the sphere is connected. It is a simply connected open domain, since its complement is the connected continuum $E$. It admits an exterior Riemann map
\[
 \Phi:\widehat{\mathbb C}\setminus E
       \longrightarrow\widehat{\mathbb C}\setminus\overline{\mathbb D},
 \qquad \Phi(\infty)=\infty .
\]
The nontriviality of $E$ ensures that this domain is conformally a disk rather than the plane. Choose two points $a_-,a_+\in E$ realizing its diameter and put $v=(a_+-a_-)/d$. The open rays
\[
 R_-=\{a_--tv:t>0\},\qquad R_+=\{a_++tv:t>0\}
\]
avoid $E$, since every point on either ray is farther than $d$ from the opposite diameter endpoint. Moreover any subset meeting both rays has diameter strictly greater than $d$. It follows from the choice of $E$ that no other fiber can meet both rays.

The curve $\Phi(\partial\mathbb D)$ is a Jordan curve in the exterior of the unit disk in the new coordinates, since $\Phi$ is holomorphic and injective on a neighborhood of the original boundary. Let $U$ be its bounded inside component. It contains the entire new closed unit disk: the unbounded side of that curve corresponds to the original exterior by the homeomorphism $\Phi$ and the normalization of infinity, so the other side is the one adjacent to the omitted continuum and contains the new unit disk. Replace the map by
\[
 F(z)=\begin{cases}
 f(\Phi^{-1}(z)), &z\in\overline U,\ |z|>1,\\
 p,& |z|\le1.
 \end{cases}
\]
This is a continuous surjection of $\overline U$ onto $W$. Continuity along $\partial\mathbb D$ follows directly from compactness: whenever $|z_j|\downarrow1$ in $U$, every cluster point of $\Phi^{-1}(z_j)$ lies in $E$ (if any cluster point were in the conformal domain, its image would have modulus one, impossible). Hence their images under $f$ converge to $p$. Other fibers are conformally relocated original fibers, and $F^{-1}(p)=\overline{\mathbb D}$. The singleton fiber values and their small Jordan neighborhoods in the target are unchanged. The map is still monotone with boundary mapped homeomorphically.

It also satisfies the same one-sided modulus inequality in $U$. Outside the new closed disk this follows by conformal coordinate invariance. The analytic equivalence of \cite[Theorem 6.18]{Nta} supplies a weak upper gradient there with squared pushforward bounded by $K$ times target area. Extend it by zero on the closed disk; the squared pushforward bound persists because the added region contributes zero. To see it remains a weak upper gradient, discard the zero-modulus family of curves containing an exceptional subcurve from the open complement, using an infinite-integral density on that family extended by zero. Along a remaining rectifiable curve, on each open parameter component outside the collapsed disk the upper-gradient inequality is valid, including its endpoint limit by continuity and monotone convergence of the length integral. All times inside the disk have the same target image $p$. If both endpoints of the full curve are outside and it meets the disk, their distance is bounded by the distance of each to $p$ and hence by the sum of the integrals on their respective initial and final outside components. If only one endpoint is outside, use its component; if neither, the image endpoint distance is zero. If the curve misses the disk, the original inequality applies directly. Thus the extension is a weak upper gradient on $U$. The local Sobolev condition holds because the map is continuous and its squared energy is locally integrable by the pushforward bound and local finite image area. The analytic equivalence yields the same weak modulus constant in the filled disk (cf.\ the single-value case of \cite[Lemma~7.1 in the preprint numbering]{NR}).

\subsection{The two conformal ray landing points}
Even though $\partial E$ need not be locally connected, the finiteness of the conformal area near $a_\pm$ forces $\Phi(R_\pm)$ to land at single points on $\partial\mathbb D$. Fix one of the endpoint rays starting at $a$ in direction $\pm v$. In a bounded neighborhood of $E$ the conformal map $\Phi$ is bounded: otherwise a sequence there would map to points approaching infinity and its inverse would tend to infinity by continuity at infinity. Thus conformality and the area formula give finite integral of $|\Phi'|^2$ over that punctured neighborhood. There is a sequence $s_j\downarrow0$ with
\[
 \int_{\partial B(a,s_j)\setminus E}|\Phi'|\dd s\longrightarrow0.
\]
Indeed if the circle integrals were bounded away from zero at every sufficiently small radius outside a null set, then Cauchy--Schwarz on each circle would give an integral of $|\Phi'|^2$ there at least a positive constant times $1/s$. Polar integration would diverge. Choose radii for which the displayed integrals are finite as well.

For a sufficiently small such radius the circle meets $E$, by connectedness of $E$ and the existence of its second diameter endpoint. The open arc of its complement of $E$ containing the ray intersection therefore has endpoints on $E$ (possibly the same endpoint if only that point of the circle lies in $E$). Its image is a simple finite-length open arc with length tending to zero. Both ends have limits by finite length, and these limits lie on the unit circle, since an interior conformal-domain limit would have an inverse interior to the original complement rather than a point of $E$. If the two limits differ, the image arc is a crosscut of the exterior disk joining distinct circle points. If they coincide, the image arc together with its endpoint forms a Jordan curve. In either case it separates the exterior disk into two sides, one not containing infinity. The image ray crosses this arc only once and crosses transversely there, as follows from the original circle-ray intersection and the conformality at that interior point. Its part extending to infinity lies on the unbounded side. Hence its whole tail towards the original endpoint $a$ lies on the bounded side. This side lies within a ball centered at one of the arc endpoints with radius at most twice the arc length: the arc is contained in such a ball by its length estimate, and the portion of the exterior disk outside that ball connects to infinity (the union of the two closed disks, the unit disk and the small ball centered on its boundary, has connected complement). Thus the diameter of these bounded sides tends to zero. The image ray tail has a unique cluster point on the unit circle, proving the claimed landing.

Adjoin to each image ray its landing point and the radius from the origin to that point, obtaining paths $L_-$ and $L_+$ from zero to infinity. They are closed as subsets of the sphere (including infinity). Outside the new unit disk, no non-$p$ fiber of $F$ can meet both paths, since this would give an original fiber meeting both original rays, of diameter larger than $d$. Choose $\xi$ on the unit circle distinct from both landing points. Then for small enough $r>0$ the closed ball
\[
 B=\overline B(\xi,3r)
\]
is contained in $U$ and disjoint from both paths (their images are closed and do not otherwise meet the unit circle). We shall use this ball to find the separation needed by Lemma~\ref{twoarc}.

\subsection{Finding an exterior approach to the collapsed value}
Set $S=F(B)\subset\operatorname{int}W$. It is compact and contains $p$, since $B$ intersects the collapsed disk. Let $O_*$ denote the component of $W\setminus S$ containing $\partial W$, which exists because $S$ is compact in the interior and the boundary is connected. We claim $p\in\overline{O_*}$.

Suppose not. Then the relative boundary $J=\partial_W O_*$ is compact in $S\setminus\{p\}$ and separates $p$ from $\partial W$. Indeed $O_*$ is a component of a relatively open subset of the locally path-connected closed disk, hence is relatively open there; its boundary lies in $S$. Any path from $p$ outside its closure to the boundary of $W$ in $O_*$ must meet this relative boundary. Define $J_-$ and $J_+$ to be the sets of points $y\in J$ whose full fibers meet $L_-$ and $L_+$ respectively. They are compact as the images of compact intersections with the closed paths in $\overline U$. They are disjoint by the diameter maximality property. Choose a finite union $G$ of open Jordan disk neighborhoods of points of $J_+$ with closures inside $\operatorname{int}W$ and disjoint from $J_-$, and with boundary of each disk consisting of singleton fiber values. Existence follows from the neighborhood basis proved above and compactness of $J_+$. If $J_+$ is empty take $G=\varnothing$. The boundary $\partial G$ is included in the union of the individual boundaries, so $J\cap\partial G$ consists of singleton fiber values. Since $J\subset F(B)$, each such singleton preimage belongs to $B$.

Consider the compact subsets of the new parameter plane
\[
 M_+=B\cup F^{-1}(J\cap\overline G),\qquad
 M_-=B\cup F^{-1}(J\setminus G).
\]
Their intersection is exactly the connected disk $B$, because any additional point of intersection would be the singleton fiber of a point in $J\cap\partial G$, already in $B$. The set $M_+$ misses $L_-$: the ball does, and $J\cap\overline G$ misses $J_-$ by construction. Similarly $M_-$ misses $L_+$ because $J_+\subset G$. Thus neither set separates zero from infinity on the sphere. By Janiszewski's planar separation theorem (for two compact sets with connected intersection, neither separating a given pair of exterior points, their union does not separate the pair; see \cite[Theorem 6.6]{Yin}), their union cannot separate these points. But the union contains all of $F^{-1}(J)$, which does separate zero from infinity: a path from zero to outside $\overline U$ must reach $\partial U$, and before its first such arrival its image under $F$ connects $p$ to $\partial W$ and hence meets $J$. This contradiction proves $p\in\overline{O_*}$.

Select interior points of $O_*$ tending to $p$ and join each to $\partial W$ by a simple compact arc $P_j$ in $O_*$ meeting the boundary only at its final endpoint. This is possible because $O_*$ is a connected open region in the closed disk, and contains a collar of the boundary disjoint from $S$; one can connect by simple arcs in its interior and then extend in a small collar. Their complete preimages avoid $B$, hence lie outside $\overline B(\xi,3r)$. The starting preimages approach the new collapsed disk: otherwise compactness gives a limit point outside it mapping to $p$, impossible. Their diameters have a positive common lower bound since they also meet $\partial U$, at positive distance from the new closed disk.

For the other arc, take regular small Jordan circles about $p$ in $W$, with diameter and maximum distance from $p$ tending to zero and singleton fibers on each curve. Their complete preimages under $F$ are simple Jordan curves surrounding the new unit disk (the old regular preimage avoids the original fiber and is transported by $\Phi$). They tend uniformly in radial distance to the unit circle: their points lie outside the unit disk, and a subsequence at radial distance bounded away from it would limit to a point outside the disk mapping to $p$, a contradiction. Each preimage curve meets the ray from zero through $\xi$, so has a point approaching $\xi$. Follow from that point along the Jordan curve to its first point at distance $r/2$ from $\xi$, which exists because the whole curve surrounds the unit disk (decrease $r$ if necessary). The resulting compact simple arc lies in $B(\xi,r)$, with diameter at least $r/4$ for large $j$. Its image $H_j$ is a simple compact arc and its full preimage is exactly the chosen arc, because the regular circles consist entirely of singleton fiber values. Its distance to the unit disk tends to zero. Together $H_j,P_j$ now give all hypotheses of Lemma~\ref{twoarc} for $F$, contradicting the annular product bound under either second-family convention.

Hence $f$ was injective on $W$, and the original local point under consideration having a singleton fiber follows. Since that point was arbitrary, every interior weak parametrization on an open target disk is injective. As a continuous bijective proper map (or by invariance of domain), it is a homeomorphism. 

\section{From annuli to quasiconformal coordinates}
Suppose one of the products in Theorems~\ref{main} and \ref{loops} is bounded by $C<\infty$. The preceding argument yields interior homeomorphic weak parametrizations $h:\Omega\to W$, with \eqref{weak} on the source and with $\Omega$ a planar disk or the plane. For $\overline B(y,2r)\subset\Omega$ consider the annulus
\[
 A=h(\{z:r\le |z-y|\le2r\}).
\]
The source family of concentric circles of radii $r<t<2r$ has modulus $\log 2/(2\pi)$. Indeed on each circle Cauchy--Schwarz requires the integral of the squared density to be at least $(2\pi t)^{-1}$; the density $(2\pi |z-y|)^{-1}$ attains the integrated bound. The image circles belong to both second families, so the weak inequality gives
\[
 M(A)\le \frac{2\pi KC}{\log 2}.
\]
Every path in $\Omega$ meeting the inner ball and the complement of the outer ball has a subpath joining the circles. Its image therefore has a connecting subpath in $A$, and the entire image family has modulus bounded by the same constant.

We apply Williams' ring criterion \cite[Theorem 1.2]{Williams} to the inverse homeomorphism $u=h^{-1}$. In that criterion the target measure $\nu$ is doubling; writing $\mathcal A(y,r,\lambda r)$ for the relative paths meeting $B(y,r)$ and the complement of $B(y,\lambda r)$, the sufficient hypothesis is
\[
 \liminf_{r\downarrow0}
 \frac{r^2\Mod(u^{-1}\mathcal A(y,r,\lambda r))}{\nu(B(y,r))}
 \le K'
\]
at every target point, for fixed $\lambda>1$. The conclusion is the one-sided modulus bound $\Mod(\Gamma)\le K''\Mod(u\Gamma)$ in the domain of $u$. Here the target is Euclidean, $\lambda=2$, and the denominator is $\pi r^2$ at every sufficiently small radius. Thus the inverse also satisfies a uniform modulus inequality. Together with \eqref{weak}, this makes $h$ quasiconformal in the interior.

In particular the interior is locally reciprocal. The local-to-global uniformization theorem \cite[Theorem 5.7]{Nta} yields a quasiconformal parametrization of the whole interior by a smooth Riemannian surface. The moduli of opposite-side connecting families of a topological quadrilateral in a smooth Riemannian surface are reciprocal, by conformal rectangular coordinates in the disk. Orientation of the whole surface is not necessary, since the quadrilateral interior is an orientable disk. The modulus inequalities of the global parametrization consequently give reciprocity on $\operatorname{int}X$.

\subsection{Boundary collapse for the loop test}
Now assume $M(A)L(A)\le C$ on all annuli including those meeting the surface boundary. In a boundary half-disk coordinate chart, take the image of a smaller closed half-disk centered at the boundary point. This gives a compact metric closed disk $V$ which contains a relative neighborhood of the point and whose disk interior lies in $\operatorname{int}X$. Its interior is contained in the reciprocal interior of $X$ and hence satisfies the uniform upper bound on opposite-side quadrilateral modulus products. By Ntalampekos--Romney \cite[Corollary 7.6 in the preprint numbering]{NR} there is a continuous monotone weakly quasiconformal map $h:\overline{\mathbb D}\to V$ whose restriction to the open disk is a quasiconformal homeomorphism onto the disk interior. Denote the weak constant on the closed disk by $K$ and the two-sided interior modulus constant by $K_0$. Every boundary point maps to the disk boundary: an interior value has an isolated interior preimage and its fiber is connected, hence that preimage is the whole fiber.

Use a Möbius coordinate in the closed upper half-plane, omitting one boundary point. A nondegenerate boundary fiber is a proper connected compact subset of the unit circle, hence a closed arc containing a nonempty relatively open arc. If such a fiber exists, affine changes of the half-plane coordinate allow us to assume $[-3,3]\times\{0\}$ maps to one point $p$. For $0<\delta<1/4$ set
\[
 B_\delta=[-1,1]\times[2\delta,1],
 \qquad A_\delta=V\setminus\operatorname{int}h(B_\delta).
\]
The rectangle lies in the open half-plane, on which $h$ is a homeomorphism; $A_\delta$ is therefore a closed topological annulus. The vertical segments over $x\in[-1,1]$ from height zero to height $2\delta$ have connecting images. In the source, their modulus is $2/(2\delta)=1/\delta$ by integration of Cauchy--Schwarz on the segments and by the constant density $1/(2\delta)$. Conformal change of coordinates and the weak inequality on the closed disk give
\begin{equation}\label{vertical}
 M(A_\delta)\ge \frac1{K\delta}.
\end{equation}
For $3/2<t<2$, let $U_t$ be the three-segment path from $(-t,0)$ through $(-t,t)$ and $(t,t)$ to $(t,0)$. Its image is a closed loop at $p$ and has nonzero winding in $A_\delta$. To see this, close the corresponding interior rectangle at height $\epsilon<\delta$, and let $\epsilon\downarrow0$. The vertical sides at $x=\pm t$ lie outside $[-1,1]$, and the horizontal sides are at heights $\epsilon<2\delta$ and $t>1$. Uniform continuity of $h$ on this compact rectangle takes its bottom edge at height $\epsilon$ uniformly to the collapsed boundary arc. Thus the image loops avoid the inner hole, wind once about it by the interior homeomorphism, and converge uniformly to the closed image of $U_t$ after inserting constant endpoint portions. Winding number is unchanged for sufficiently uniformly close loops in the annular coordinates.

The source modulus of these paths is at least
\[
 c_0=\int_{3/2}^2\frac{dt}{4t}=\frac14\log(4/3).
\]
In fact Cauchy--Schwarz along each three-segment path of length $4t$ gives an integral of squared density at least $1/(4t)$; integration over $t$ is bounded by the total area integral because the three swept regions are pairwise disjoint up to null boundaries, with Jacobian one. The weak inequality on the closed disk now implies $L(A_\delta)\ge c_0/K$. Multiplication by \eqref{vertical} contradicts the assumed product bound as $\delta\downarrow0$. All boundary fibers are therefore singletons, and compactness gives a homeomorphism on the entire closed disk.

\subsection{A bound on paths in thin boundary strips}
Injectivity up to $\partial V$ alone does not rule out boundary distortion. Keeping $A_\delta$ and $U_t$ in the same coordinates (without assuming any boundary collapse), Let $\mathcal T_\delta$ be the paths joining the vertical sides of $[-3,3]\times[0,\delta]$ inside that strip. For each such path and every $3/2<t<2$, take the portion from its last hit of $x=-t$ before its first subsequent hit of $x=t$; reverse the path if necessary. This portion stays between those vertical lines and joins $U_t$ at its two endpoints. Joining it to the portion of $U_t$ between these endpoints gives a closed path in the annulus, winding once about the hole. Indeed the strip portion can be continuously deformed relative to its endpoints to a polygonal segment below height $\delta$, never meeting the hole above $2\delta$.

Consider any admissible density for $L(A_\delta)$. If its cost on every rectifiable $h(U_t)$ is at least $1/2$, its area cost is at least $c_0/(4K)$. Otherwise fix a rectifiable image $h(U_t)$ with cost less than $1/2$. Every rectifiable image of a strip path then has cost at least $1/2$, by the winding-loop construction just given. Extending densities by zero outside the annulus as needed proves
\begin{equation}\label{thin}
 \frac14\min\left\{\frac{c_0}{K},\Mod(h\mathcal T_\delta)\right\}
 \le L(A_\delta)\le CK\delta.
\end{equation}
The last inequality follows from \eqref{vertical}, which remains valid by the weak inequality on the closed disk. Fix $\delta<1/4$ so small that $4CK^2\delta<c_0$. It follows that $\Mod(h\mathcal T_\delta)\le 4CK\delta$. Translation along the real line and positive common scaling of the construction leave its Euclidean moduli unchanged. Thus the same bound holds for all translated and scaled strips of aspect ratio $6/\delta$ in these half-plane coordinates.

\subsection{The inverse modulus bound up to the boundary}
For $y\in\partial\mathbb D$, take a Möbius coordinate sending $y$ to zero, with derivative modulus $a>0$ there. At small enough $r$, on the relative ball of radius $40r$ the distance to zero in these coordinates is between $a/2$ and $2a$ times distance to $y$. Put $s=2ar$. A path meeting the radius-$r$ ball and the complement of the radius-$40r$ ball has a portion in the coordinate half-disk of radius $8s$ joining radius at most $s$ to radius $8s$: at the first exit from the original $40r$-ball the coordinate modulus would be at least $20ar=10s$.

If this portion stays at or below height $\delta s$, its horizontal projection crosses $[s,7s]$ or $[-7s,-s]$. Indeed the starting horizontal coordinate has modulus at most $s$, while the final one has modulus at least $s\sqrt{64-\delta^2}>7s$ since $\delta<1/4$. The corresponding strip subpath has image modulus uniformly controlled by \eqref{thin} and the preceding scaling observation. If the maximal height exceeds $\delta s$ and the minimum height is less than $\delta s/2$, take the subportion from its last crossing of height $\delta s/2$ before first reaching $\delta s$ (reversing orientation if necessary). It stays in that closed height band, hence in the open half-plane, and has Euclidean length at least $\delta s/2$. If the minimum height is at least $\delta s/2$, take the entire portion, whose endpoint separation is at least $7s$. In both latter cases the chosen interior subpath lies in the half-disk of radius $8s$ and has length at least $\delta s/2$. The constant density $2/(\delta s)$ on that half-disk is admissible for the chosen interior subpaths; its squared area cost is at most $128\pi/\delta^2$. Interior quasiconformality bounds the modulus of their images by $128\pi K_0/\delta^2$. Taking the union of the two strip alternatives and the interior alternatives, subpath monotonicity and subadditivity bound $\Mod(h\mathcal A(y,r,40r))$ independently of $y$ and all sufficiently small $r$.

For interior points the same bound, with a possibly increased constant, follows directly from interior quasiconformality and the usual Euclidean annular density. The closed Euclidean disk with relative Euclidean area is doubling and its small balls have area bounded below by a uniform positive multiple of $r^2$, including at boundary points. The Williams criterion with $\lambda=40$ applied to $h^{-1}$ therefore provides the reverse modulus inequality on the closed disk. The weak forward inequality already holds there.

In particular if $p\in\partial X$, the relative modulus of curves from $B_X(p,r)$ to the complement of any fixed ball about $p$ tends to zero as $r\downarrow0$. To verify this locally, pick a smaller fixed relative neighborhood of $p$ contained in the disk $V$ above and in that fixed ball. Every escaping path contains a subpath in $V$ reaching its boundary. By the homeomorphism these subpaths pull back to paths starting within a Euclidean distance $\epsilon(r)\to0$ of $h^{-1}(p)$ and reaching some fixed positive distance $b$. The logarithmic density
\[
 \frac{\mathbf 1_{\{\epsilon(r)<|z-h^{-1}(p)|<b\}}}
 {|z-h^{-1}(p)|\log(b/\epsilon(r))}
\]
has squared area integral at most $2\pi/\log(b/\epsilon(r))\to0$. The reverse modulus inequality for $h^{-1}$ (equivalently the upper modulus comparison for $h$) transfers this vanishing to $V$, hence to $X$ by the subpath property. The boundary point-capacity condition together with interior reciprocity is precisely the characterization in \cite[Theorem 5.10]{Nta}. This proves full reciprocity under the loop test, and consequently also under the stronger intersection test $M(A)I(A)\le C$.

\section{The universal upper constant}
\begin{lemma}\label{smooth}
Let $Y$ be a compact subset of a smooth Riemannian surface, possibly with boundary, with restricted distance and area. Suppose two path families in $Y$ have all pairs intersecting and positive uniform lower bounds on image diameter. Suppose also that for each length bound $T$, the pairs $(\alpha,c)$ with $\alpha:[0,1]\to Y$ in each family and $\Lip\alpha\le c\le T$ form compact sets. Then their $2$-modulus product is at most one.
\end{lemma}
\begin{proof}
First restrict to paths of length at most $T$; every rectifiable path has a constant-speed parametrization, so the compact path-pair formulation yields the same modulus constraints. Denote the two truncated moduli by $A_i$. For a common diameter lower bound $d_0>0$, the constant $1/d_0$ is admissible already for either full family, with energy $m(Y)/d_0^2$. Thus both full moduli are finite. When either truncated modulus vanishes, its product is zero. When both are positive a compact duality argument, as in the measure-modulus duality of \cite{ADS}, gives probability plans $\Pi_i$ on the respective pairs with
\begin{equation}\label{mean}
 \int c\int_0^1\mathbf1_E(\alpha(t))\,dt\,d\Pi_i(\alpha,c)
 =\int_E g_i\,dm,\qquad
 \|g_i\|_2\le A_i^{-1/2}.
\end{equation}
Indeed, the set of average measures on the left is weak-star compact and convex, by continuity of their integrals against continuous functions on $Y$. The measures with nonnegative $L^2$ density of norm at most $A_i^{-1/2}$ form a second weak-star compact convex set, by weak compactness of the $L^2$ ball. If the two sets were disjoint, a continuous separating function could be replaced by its positive part, increasing its minimum integral over path pairs and retaining the supremum over nonnegative densities. Dividing the positive part by its minimum path-pair integral would produce a continuous admissible density of squared norm less than $A_i$. Admissibility follows by taking constant-speed parametrizations, while any other allowed parametrization does not reduce the integral. This contradicts the definition of the modulus and proves \eqref{mean}.

We next show that almost every pair of paths intersects at interior times where both paths are differentiable. Extend $g_i$ by zero into a relatively compact smooth neighborhood of $Y$, with area measure $m$ now on the neighborhood. Uniformly for sufficiently small balls centered in $Y$, the ambient area of a radius-$r$ ball is between positive constant multiples of $r^2$; this also holds in boundary charts. All balls used below, including their fixed enlargements, are taken inside this neighborhood relative to the surface.

Let $N$ be an ambient area-null set and consider $\Pi_1$. Fix a common positive lower bound $d_0$ for the image diameters in both families. For balls $B=B(x,r)$ of radius $r<d_0/100$, the probability of first-plan paths meeting $5B$ is bounded by
\[
 b(B)=r^{-1}\int_{10B}g_1\,dm .
\]
Such a path has a portion from $5B$ to the complement of $10B$ because its diameter is at least $d_0$, and the integral of $c\,dt$ over this portion is at least $r$. Similarly every second path meeting $5B$ has line integral at least $b(B)$ against
\[
 h_B=r^{-2}\mathbf1_{10B}\int_{10B}g_1\,dm.
\]
Let $U$ be a relatively open neighborhood of $N\cap Y$. The five-ball covering lemma gives disjoint small balls $B_j$ centered in $N\cap Y$ with $100B_j\subset U$ whose fivefold enlargements cover $N\cap Y$. The radii can be chosen below any given positive threshold. Write $\mathcal M$ for the local maximal operator with averages divided by the area of the fivefold enlarged ball. Its weak $(1,1)$ estimate follows by the five-ball selection and summing the integrals on disjoint balls; its $L^\infty$ norm is at most one. Integration of the weak bound on the portions $|f|>t/2$ proves its strong $L^2$ bound. For $f\ge0$ and $x\in B_j$, uniform upper and lower ball-area estimates yield
\[
 \int h_{B_j}f\,dm
 \le r_j^{-2}m(50B_j)^2\mathcal M(g_1\mathbf1_U)(x)\mathcal M f(x)
 \le C m(B_j)\mathcal M(g_1\mathbf1_U)(x)\mathcal M f(x).
\]
Averaging over $B_j$, summing the disjoint balls, and using Cauchy--Schwarz and the maximal bounds proves
\[
 \left\|\sum_jh_{B_j}\right\|_2\le C'\|g_1\mathbf1_U\|_2.
\]
Use open neighborhoods of the null set with the last norm tending summably to zero, and repeat the cover with radii tending to zero. The resulting sum of densities is in $L^2$. On every second path for which the first-plan outer probability of intersections in $N$ is positive, each cover contributes at least that same positive probability to its integral by countable subadditivity of outer probability. The sum thus has infinite line integral. Such second paths form a modulus-zero family. By \eqref{mean} a modulus-zero family has plan outer measure zero: one may sum admissible densities of summable norms to obtain an $L^2$ function with infinite path integrals on the exceptional family. The averaged arc-length integral is bounded by its integral against $g_2$. This proves that almost every path pair has no intersections in $N$.

By Lebesgue differentiation in smooth coordinates, the points at which
\[ \limsup_{r\downarrow0}r^{-2}\int_{B(x,2r)}g_1\,dm=\infty \]
form a null set. Off this set split by positive integers $j$ into groups with $\int_{B(x,2r)}g_1\,dm\le jr^2$ for all sufficiently small $r<1/j$. The probability that a first-plan path hits $B(x,r)$ for such a point is at most $jr$, using the diameter lower bound and the same exit estimate. For a fixed second Lipschitz path, cover any time-null subset whose image lies in this group by time intervals of arbitrarily small total length. In each interval meeting the set, choose a center time from it; the image is covered by balls centered there of radii at most twice the Lipschitz constant times the interval lengths. The sum of encounter probabilities tends to zero. Taking the countable union of groups, and using the preceding null-set result, rules out intersections at any time-null subset of almost every second path. In particular it excludes endpoints and the nondifferentiability times in smooth charts. By symmetry the same exclusion holds for the first path. \par To check joint measurability, note that the intersection equality is closed in the path and time variables, the nondifferentiability condition is Borel by the Cauchy criterion for rational difference quotients in charts, and the projections to the pair of paths are analytic in the Polish path-pair spaces. Analytic sets are universally measurable, in particular measurable for the completion of the product probability; hence Fubini applies. Almost every pair intersects at interior times at which both paths are differentiable.

At such an intersection, write the path parameters as $t=t_0+rx/c$ and $u=u_0+ry/d$, with speed bounds $c,d$ respectively. In orthonormal smooth coordinates at the intersection, their two normalized velocities $v,w$ have norms at most one. The upper limit of the distance between the corresponding points divided by $r$ is at most $|xv-yw|$. This follows from differentiability and the local straight-segment upper bound for Riemannian distance, including in half-plane boundary charts. On each bounded parameter rectangle Fatou's lemma now gives, followed by exhaustion,
\[
 \liminf_{r\downarrow0}\frac{cd}{\pi r^2}
 \int_0^1\int_0^1\mathbf1_{\{\dist(\alpha(t),\beta(u))<r\}}\,dt\,du\ge1.
\]
Indeed the preimage of the open unit disk under the linear map $(x,y)\mapsto xv-yw$ has area $\pi/|\det(v,w)|\ge\pi$ when $\det(v,w)\ne0$, and infinite area otherwise. Fatou over independent probability plans and \eqref{mean} imply
\[
 1\le \liminf_{r\downarrow0}\int g_1(x)
 \frac{\int_{B(x,r)}g_2(z)\,dm(z)}{\pi r^2}\,dm(x)
 \le \|g_1\|_2\|g_2\|_2.
\]
For the last inequality, the symmetric kernel $\mathbf1_{\{\dist(x,z)<r\}}/(\pi r^2)$ has both marginals bounded by $1+o(1)$ uniformly on the compact set, using the small-ball area upper bound in smooth charts, which remains true at boundary points. Apply Cauchy--Schwarz to integration against this kernel to bound the integral by $(1+o(1))\|g_1\|_2\|g_2\|_2$. We obtain $A_1A_2\le1$.\par Each truncated family tends to the full family in modulus, since adding the constant density $1/T$ on $Y$ to an approximate admissible density for the truncation covers all longer curves at an additional $L^2$ norm at most $m(Y)^{1/2}/T$. If a full modulus is zero, the other is finite by the diameter lower bound and constant density. Passing to the limit completes the proof.
\end{proof}

For any closed annulus in a smooth Riemannian surface, apply Lemma~\ref{smooth} to its connecting family and the family defining $I(A)$. The first family has image diameter at least the distance between the disjoint compact boundary components. The second family meets two fixed disjoint compact connecting arcs, hence also has image diameter bounded below. The endpoint condition and each individual condition of meeting a fixed compact path are closed under uniform convergence; the condition of meeting every connecting path is their arbitrary closed intersection. Arzel\`a--Ascoli gives compactness with each Lipschitz bound, including the speed parameter. Consequently $M(A)I(A)\le1$ also when annulus boundaries have positive area or paths follow the boundary. Both other products are bounded by this product.

For a reciprocal metric surface, the uniformization theorem \cite[Theorem 5.7 and (5.5)]{Nta} supplies a homeomorphism from a smooth Riemannian surface for which the modulus of any family increases by at most $\pi/2$. Pull back the entire closed annulus and both families by this homeomorphism. The topological definitions of all three second families are preserved. Applying the preceding inequality and the two forward bounds gives
\[
 M(A)S(A)\le\pi^2/4,\qquad
 M(A)L(A)\le\pi^2/4,\qquad M(A)I(A)\le\pi^2/4.
\]

\begin{lemma}[Increasing families]\label{below}
If $\Gamma_j$ is an increasing sequence of curve families, then
$\Mod(\bigcup_j\Gamma_j)=\lim_j\Mod(\Gamma_j)$.
\end{lemma}
\begin{proof}
The inequality from right to left is monotonicity, and suffices if the limit is infinite. Otherwise take nonnegative admissible $\rho_j$ with $\|\rho_j\|_2^2\le\Mod(\Gamma_j)+1/j$. A subsequence converges weakly to $\rho\ge0$. By Mazur's lemma take convex combinations $\sigma_k$ of tails starting at indices at least $k$, with $\|\sigma_k-\rho\|_2\le2^{-k}$. Thus $h=\sum_k|\sigma_k-\rho|\in L^2$. The curves on which $\int h\,ds=\infty$ form a zero-modulus family, since $h/n$ is admissible for each $n$. On any remaining curve of $\Gamma_j$, the $\sigma_k$ are admissible for $k\ge j$ and their line integrals converge to that of $\rho$ in the sense that the error integrals tend to zero. Adding a witness of arbitrarily small norm for the exceptional family gives admissibility everywhere. Weak lower semicontinuity gives the reverse inequality.
\end{proof}

If only the interior of $X$ is reciprocal, choose annular coordinates $S^1\times[0,1]$ on $A$ and restrict to $[1/j,1-1/j]$ for integers $j\ge3$, obtaining compact annuli $A_j$ in the surface interior. Invariance of domain, applied also in a local double if necessary, puts the open annulus in $\operatorname{int}X$. Every original connecting path has a connecting subpath in $A_j$, so $M(A)\le M(A_j)$. The strictly separating families in $A_j$ increase to the strictly separating family in $A$: compact images stay away from the two original boundaries, and the two removed collars extend any connecting path to the original boundary components. Separation in either annulus therefore implies separation in the other whenever the curve is contained strictly inside $A_j$. By Lemma~\ref{below} we conclude that $M(A)S(A)\le\pi^2/4$, including the case $M(A)=0$, since $S(A)<\infty$ by the uniform diameter lower bound.

\section{Boundary distinction and sharpness}
\subsection{A disk with a collapsed boundary edge}
Consider the Euclidean unit square with its bottom edge identified to one point $p$, with distance between representatives $z,w$ given by
\[
 d([z],[w])=\min\{|z-w|,z_2+w_2\}.
\]
This is the metric quotient by the bottom edge: a path using the identification can reach the bottom in distance $z_2$ and leave it in distance $w_2$, whereas paths avoiding it require at least the Euclidean distance. The quotient is a closed topological disk, since $(x,y)\mapsto(xy,y)$ descends to a continuous bijection onto a closed triangle. The metric is locally Euclidean away from $p$ and the point itself has zero Hausdorff area, so the area is finite and the surface interior is a Euclidean domain. This collapsed-edge disk follows the example of Ikonen \cite{Ikonen}. The strict test has product at most one, by the interior exhaustion argument and the smooth intersection bound. In contrast, each of the vertical segments over $x\in(0,1)$ joins $p$ to the set at distance one from $p$. Its line integral is the ordinary vertical integral over $(0,1)$, since local metric lengths agree there. For every density admissible for the relative condenser from the radius-$r$ ball about $p$ to the complement of the radius-$1$ ball, all these vertical paths have integral at least one. Cauchy--Schwarz and integration in $x$ require squared area cost at least one for every $0<r<1$. Point capacity at $p$ does not vanish. The surface is not reciprocal despite satisfying the strict annular test.

\subsection{Sharpness on a normed cylinder}
Let $X$ be the flat cylinder of circumference $\ell>0$ and height $a>0$ with the metric induced by the norm $\|(x,y)\|_1=|x|+|y|$ on its Euclidean covering strip. Its Hausdorff area is $\pi/2$ times ordinary Euclidean area, since the norm unit ball is the diamond of area two (the normalized Hausdorff area density of a normed plane is the Euclidean disk area divided by the norm-ball area). The cylinder is reciprocal by its bi-Lipschitz equivalence to the Euclidean cylinder. Take the entire cylinder for $A$. A connecting path must change height by $a$, and the family of all vertical segments gives the matching lower bound by Cauchy--Schwarz. Hence
\[
 M(A)=\frac{\pi\ell}{2a}.
\]
Every strictly separating path projects onto the entire horizontal circle, since otherwise it misses a vertical connecting path. This is also true for the family defining $I(A)$, and for every nonzero-winding loop. Such a path has length at least $\ell$ (the projection is $1$-Lipschitz and its image has one-dimensional length $\ell$). The constant density $1/\ell$ is admissible for all three families. The horizontal circles at heights $0<t<a$ belong to each of them and give the matching lower bound by integration. Thus $S(A)=L(A)=I(A)=\pi a/(2\ell)$, so that $M(A)S(A)=M(A)L(A)=M(A)I(A)=\pi^2/4$. This proves sharpness and completes both theorems.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}